\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,fancyhdr,xcolor}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\dif}{\mathbin{\text{\textbackslash}}}
\allowdisplaybreaks[2]
\title{The hitting time for common Hamilton completion\protect\\of fixed matchings in the random graph process}
\author{}
\date{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\begin{document}
\maketitle
\begin{abstract}
Fix an integer $k\geq1$ and any deterministic family of $k$ pairwise edge-disjoint perfect matchings on an even vertex set. With high probability, the random graph process contains a perfect matching whose union with each fixed matching is a Hamilton cycle, exactly when its last isolated vertex disappears. The failure probability is uniform in the fixed family. This answers the fixed-family question of Glock, Lichev and Sgueglia. The new ingredient is a simultaneous oriented-path estimate for one shared random matching: contracting all exposed alternating paths leaves two obstruction labels for each unvisited port, irrespective of the length of the contracted paths.
\end{abstract}

\section{Statement and relation to earlier work}
Let $G_m$ be the uniform random graph process on $[n]$: it adds the next edge of a uniformly random ordering of all vertex pairs. Put $\tau_1=\min\{m:\delta(G_m)\geq1\}$. Use the color red for the matching sought; a red edge equal as an unordered pair to a fixed edge is, until the final step, represented by two parallel copies of distinct colors.

\begin{theorem}\label{thm:main}
For fixed $k\geq1$, even $n\to\infty$, and any predetermined pairwise edge-disjoint perfect matchings $F_1,\dots,F_k$ on $[n]$, with probability $1-o(1)$ there exists a perfect matching $M^*\subseteq G_{\tau_1}$ such that every $M^*\cup F_i$ is a Hamilton cycle. The probability error is uniform over the choice of such a deterministic family. The first time when a common completion exists is therefore $\tau_1$ with high probability.
\end{theorem}

A completion requires a perfect matching in $G_m$, and is preserved by edge addition. The asserted uniformity is a bound for each fixed input, not a simultaneous event over all inputs and not an adaptive-choice statement. The fixed matchings need not belong to $G_{\tau_1}$. This settles the first question in Section~5 of Glock--Lichev--Sgueglia~\cite{GLS}, not their Theorem~1.3 (which chooses all matchings from the growing graph at a different hitting time). The common-completion counts in the complete graph in~\cite{LS} do not impose the sparse random restriction. We adapt the one-movable-matching part of the rotation method in~\cite[Section~4]{GLS}. Our new simultaneous orientation estimate supplies the necessary deterministic good-edge bound, with no independent shuffling of the fixed colors.

\section{The initial matching and the independent reservoir}
Give each pair independent marks for $G_0\sim G(n,p_0)$ and $R\sim G(n,p_R)$, with
\[
 p_0=0.8\log n/n,\qquad p_R=0.1\log n/n,\qquad p_b=1-(1-p_0)(1-p_R).
\]
Conditionally on the two marks, give the pair an independent uniform time on $[0,p_b]$ if at least one mark is present and on $[p_b,1]$ otherwise. The times are unconditionally independent uniforms. Let $G^+$ be the graph at time $2\log n/n$. Whp
\[
 G_0\cup R\subseteq G_{\tau_1}\subseteq G^+ .
\]
Indeed at time $p_b\sim0.9\log n/n$ the expected isolated count tends to infinity and its variance divided by the squared mean tends to zero (two prescribed vertices are both isolated with probability $(1-p_b)^{2n-3}$). At time $2\log n/n$ the expected isolated count is $o(1)$.

Fix a sufficiently small $\eta>0$ and let $S=\{v:d_{G_0}(v)<\eta\log n\}$. A binomial lower-tail bound, even after ignoring any bounded number of neighbors, gives probability $O(n^{-3/4})$ at any vertex: the exponent $0.8-\eta+\eta\log(\eta/0.8)$ is greater than $3/4$. In particular $|S|\leq n^{0.3}$ whp. We use three more high-probability properties:
\begin{enumerate}
\item Distinct vertices of $S$ have no path of length at most four between them in $G^+\cup\bigcup_i F_i$.
\item No triangle or quadrilateral in $G^+$ meets $S$.
\item No fixed-color edge of $G^+$ is incident with $S$.
\end{enumerate}
For the first property, at bounded length a simple path with $h$ prescribed random-edge steps and other steps in the fixed union has at most $O_k(n^{h+1})$ possible vertex sequences. Ignoring all other path vertices in the $G_0$ degree tests for the two endpoints makes those tests independent of each other and of the path-edge times. The product bound is $O_k(n^{h+1}n^{-3/2}(2\log n/n)^h)=o(1)$. For the second property, a rooted cycle of length $h=3,4$ costs $O(n^h n^{-3/4}(2\log n/n)^h)=o(1)$. The third has $O(kn)$ candidate incidences, each of cost $O(n^{-3/4}\log n/n)$.

For each $s\in S$ choose its earliest incident edge in the process. These edges occur by $\tau_1$, and form a matching $B$ on the preceding good event. Write $U=[n]\dif V(B)$. Every $u\in U$ has at most one $G^+$ neighbor in $S\cup N_{G^+}(S)$: two different neighbors give either a path of length at most four between different vertices of $S$, or a triangle or quadrilateral through the same vertex of $S$. In the first case one shortens the resulting walk to a path; in the second the two neighbors are distinct and $u\notin S$. Thus $G_0[U]$ has minimum degree at least $\eta\log n-1$ and has even order $n-o(n)$.

We explain the matching existence input. In the notation of Zhang--Sun--Cheng~\cite[Lemma~2.7 and the proof of Lemma~5.1]{ZSC}, the small-set upper bounds (A3)--(A4) hold whp for $G_0$: their proof of these bounds only uses the upper edge probability $2\log n/n$. The only use of (A5) in the proof of Lemma~2.7 is that two disjoint sets of size at least $b^*=\lceil n(\log\log n)^{3/2}/\log n\rceil$ see an edge. For $G_0$ this follows by a union bound on pairs of size $b^*$:
\[
 \binom{n}{b^*}^{2}\exp(-p_0(b^*)^2)=o(1),
\]
since $p_0 b^*/\log(en/b^*)\to\infty$. The deterministic expansion proof of that lemma now gives Hamilton-connectedness on $U$ and does not use odd parity. Taking alternating edges of a spanning path on the even set $U$ gives a perfect matching.

On success choose $M_0$ uniformly from the perfect matchings of $G_0[U]$ and put $M=B\cup M_0$. The selection protocol only reveals $G_0$, the times on edges incident with $S$, and the independent selection randomness. If $B$ is not a matching or $G_0[U]$ has no perfect matching, the protocol reports failure. Conditional on $S,B$ and success, the marginal law of $M_0$ is uniform on all perfect matchings of $U$: arbitrary permutations of $U$ extend to permutations fixing $V(B)$ pointwise, preserving the conditional distribution and the rule. Also $R[U]$ has its binomial law and is independent of the selection data conditional on the resulting $U$. To see this, after $G_0$ and hence $S$ are known, only reservoir marks incident with $S$ can affect the additional times used in the protocol. The reservoir marks outside $S$ are independent even of the random deletion of the partners of $S$. None of the three separation properties, the inclusion by $\tau_1$, or any event involving unseen edges of $R[U]$ is used as a conditioning event in these conclusions.

For each $F_i$, the colored union $B\cup F_i$ has no closed alternating component on the separation event. A component using at least two edges of $B$ joins the $S$-ends of two successive such edges in at most three steps, and a doubled edge is excluded by property 3. Therefore each cycle of $M\cup F_i$ contains red edges in $U$. Also each alternating path of $B\cup F_i$ can be replaced by the edge joining its two ends in $U$. The resulting perfect matching on $U$ depends only on $B$ and $F_i$ and the addition of uniform $M_0$ produces at most $\log^2 n$ cycles whp. In fact, in the usual sequential alternating exploration the conditional probability to close the current cycle is exactly $1/(u-1)$ when $u$ red vertices remain unmatched in the exposure, so the expected number of cycles is $O(\log n)$. The same estimate holds regardless of the separation event by counting the cycles on $U$ separately from any fully exposed component; the latter are eliminated via the separate separation bound. Markov's inequality and fixed $k$ give the claim.

\section{A simultaneous oriented-path estimate}
\begin{lemma}\label{lem:mix}
Fix $k$ and deterministic $F_1,\dots,F_k$ as above. Let $B$ be any partial red matching of size at most $n^{0.3}$, and complete it with a uniform red matching on the remaining vertices to form $M$. Let $\alpha=1/(10k)$ and $t=\lfloor n^{1-\alpha}\rfloor$. With probability $1-o(1)$ uniformly in the data, any tuple of oriented alternating simple paths $P_i\subseteq M\cup F_i$, each with $t$ red edges and starting and ending in red, contains at least $c_k t^k/n^{k-1}$ common red edges traversed in the same direction in every path.
\end{lemma}

\begin{proof}
Fix the $k$ starting vertices; these specify the paths when they exist, since the first edge must be red. Stop any exploration that cannot produce the required simple path. Its failure to reach length $t$ is not a violation. The bounds below permit stopping; conditional upper bounds are extended by zeros and lower bounds on active stages by fictitious Bernoulli trials after stopping. There are at most $t$ unknown red-partner draws per path. At every such draw the eligible pool has $n-O_k(t)$ vertices, because only $O_k(t)$ red pairs have been explored. Conditional on the exposed red pairs the remaining red matching is uniform. We never condition on a requirement to finish a path.

\paragraph{Contraction.}
For any red-closed set $D$ of already exposed pairs, the known red edges on $D$ together with $F_i$ form paths whose two distinct ends are outside $D$, and cycles entirely in $D$. Pairing the two ends of each path gives a fixed-point-free involution $\phi$ of $[n]\dif D$. An alternating exploration outside $D$ starts at a deterministically known first external point $r$, if it has one. Thereafter every visited external point is either an actual unknown red-partner draw $y$ or the exit $\phi(y)$ from traversing the known part. This remains true if exploration stops partway through a path. Thus a future port $z\neq r$ can be visited only when $z$ or $\phi(z)$ is drawn. When the known red edge $ab$ has $p=F_i(a)$ and $q=F_i(b)$ outside $D$, the contracted path is $p,a,b,q$. A draw of $p$ enters $ab$ with direction $a$ to $b$ if the exploration has at least one more red step.

\paragraph{Few internal fixed edges.}
After $i$ paths, put $D_i=V(B)\cup\bigcup_{j\leq i}V(P_j)$. For every unprocessed color $\ell$, maintain $e(F_\ell[D_i])\leq a_i t$, with $a_i\leq 2a_{i-1}+4\epsilon$ for a small fixed $\epsilon>0$ depending on $k$ and $a_0=o(1)$. The exceptional probability at each stage is $\exp(-\Omega_{k,\epsilon}(t))$. To prove the induction, let $D=D_{i-1}$. Each draw $y$ enters $D$ via $F_i(y)\in D$ with conditional probability $O_k(t/n)$, so at most $\epsilon t$ such entrances occur outside the exceptional event. Every extra old red step within a run in $D$ uses a distinct edge of $F_i[D]$. Thus at most $(a_{i-1}+\epsilon)t+1$ old red steps occur. For a completed path there are at least $t/2$ new draws once the $a_i$ are chosen below $1/100$.
 
The new external vertices are the blocks $\{y,F_i(y)\}$ (retain only vertices actually visited), plus the starting point and exits from old red runs. The latter contribute at most $(a_{i-1}+\epsilon)t+O(1)$ exceptional vertices. A block cannot contain a fixed edge of another color because $F_i,F_\ell$ are edge-disjoint. At each draw, the $y$ that could make a new $F_\ell$ contact to previously visited vertices or $D$ lie in the union of the $F_\ell$ neighbors of that set and their $F_i$ preimages, a set of size $O_k(t)$. At most $\epsilon t$ draws do this outside the exceptional event and each creates at most two contacts. Exceptional vertices are charged at most one contact each. The resulting recurrence follows after absorbing constant errors for large $n$. All upper tails here follow by a binomial domination with trial probability $O_k(t/n)$.

\paragraph{First candidates.}
Orient each candidate $ab$ as it is traversed by $P_1$. Discard it if one of its future ports $F_j(a),F_j(b)$ lies in $D_1$, or if two of its future ports coincide. The first loss is at most $2\sum_{j>1}e(F_j[D_1])$, which is below $t/10$ for sufficiently small $\epsilon$. For the second, same-end ports cannot coincide, and coincidence at opposite ends requires $b=F_jF_\ell(a)$ for different colors. The edges with any such coincidence form a deterministic bounded-degree graph. The probability that at least $s=\lceil\epsilon t\rceil$ of its edges lie in the uniform part of the red matching is at most $\binom{O_k(n)}s(2/n)^s=\exp(-\Omega_{k,\epsilon}(t))$, by discarding non-disjoint prescribed families and exposing the rest sequentially. The edges of $B$ cost at most $o(t)$. Apply this bound only to the number of candidates provided by the first path; it is not a condition on the later undisclosed red edges. At least $t/2$ candidates survive.

\paragraph{Further stages.}
Before path $i\geq2$, use $m=\Theta_k(t^{i-1}/n^{i-2})$ red candidates that appeared in all earlier paths with their original directions and have distinct ports within each candidate, all remaining ports outside $D_{i-1}$. Truncate to a deterministic number in this order, using only the past. Use the contraction $\phi$ for color $i$, and discard the $O_k(1)$ candidates having any port equal to the first external point $r$. Current-color port pairs $\{p,q\}$ are mutually disjoint across candidates. A pair can be consumed only when one of its two ports is drawn; the conditional chance of any such draw is $O(m/n)$. The probability of more than $m/10$ consumptions in at most $t$ draws is $\exp(-\Omega_k(m))$. While that has not happened, the chance at each draw of hitting an unused forward port $p$ is at least $m/(2n)$. On a completed path the first $\lfloor t/3\rfloor$ draws exist and all occur before the last red step (the old red bound ensures at least $t/2$ draws). Each forward hit there therefore completes a same-direction traversal. The lower-tail failure probability for at least $c tm/n$ such successes, for some absolute $c>0$, is $\exp(-\Omega(tm/n))$.

A future port $z$ of a successful candidate is spoiled only by a draw from $\{z,\phi(z)\}$. Neither of these equals that candidate's own forward port $p$, because the future ports differ from $p,q$ and $\phi(p)=q$. Each candidate has at most $4(k-i)$ such obstruction labels. A given label occurs in a bounded number of lists: for each fixed color its port map and its composition with $\phi$ are bijections, and the candidate red edges are vertex-disjoint. Therefore, if at least $c tm/(2n)$ successes are spoiled, one can greedily select $q_0=\Theta_k(tm/n)$ of their ordered (forward, obstruction) pairs with all $2q_0$ labels distinct. For a specified set of distinct labels, the probability all appear is at most $(2t/n)^{2q_0}$, by assigning distinct draw indices and using the conditional single-label probability at most $2/n$. Counting candidate and obstruction choices gives
\[
 \binom{m}{q_0}O_k(1)^{q_0}(2t/n)^{2q_0}
 \leq (C_k t/n)^{q_0}.
\]
This leaves $\Omega_k(tm/n)$ same-direction successes with every remaining port still outside $D_i$. At the last stage no future ports need protection. The smallest order of $tm/n$ is $t^k/n^{k-1}=n^{0.9+o(1)}$, so all the exceptional probabilities, including those of the first stage, can be summed over $n^k$ choices of starts. For $k=1$ the path itself supplies the assertion. This proves the lemma.
\end{proof}

\section{Linear supply of good pivots}
A near-perfect red matching leaves two unmatched vertices $u,v$. For every fixed color the colored union has one alternating $u$--$v$ path and some cycles. With $v$ moving, a pivot replaces a red edge $ab$ by $va$, making $b$ the new unmatched end. In a cycle, either endpoint is permissible and the cycle joins the open path. On the open path oriented from $u$ to $v$, exactly the first endpoint of the edge is permissible: this joins the two pieces of the cut path without creating a new cycle. A pivot is good if it is permissible for all colors. Closing the final open path never splits a component. The description works for a doubled edge, which is a closed alternating cycle on two vertices.

Assume Lemma~\ref{lem:mix} holds and every original $M\cup F_i$ has at most $\log^2 n$ cycles. Consider any near-perfect red matching differing from $M$ in at most $\log^4 n$ edges. In each color prescribe a union of its near-factor components with at least $n/2$ vertices. Keep the fixed-color copies and the red edges still present from $M$. This deletes only $O(\log^4 n)$ edges from each original factor, so the kept pieces consist of $O(\log^4 n)$ paths and cycles. The prescribed union has at least $n/2-O(\log^4 n)$ vertices incident to kept edges, as the missing new red edges touch only $O(\log^4 n)$ vertices. Split its kept pieces into edge-disjoint paths of exactly $t$ red edges beginning and ending in red. There are at least $c n/t$ such paths per color, since the total trimming cost is $O(t\log^4 n)=o(n)$. Orient them from the fixed to the moving end inside the open path, and arbitrarily within cycles. They are paths in the original factors too. Apply Lemma~\ref{lem:mix} to each tuple of small paths and add. Each red edge belongs to at most one path per color, so there are at least $(cn/t)^k c_k t^k/n^{k-1}=c'_k n$ distinct good pivots in the intersection of the specified unions. For a moving vertex one may also exclude all $k$ fixed-color neighbors at no substantial cost.

\section{Using the reservoir}
We make explicit the single-movable-matching part of the rotation and reservation mechanism of Glock--Lichev--Sgueglia~\cite[Proposition~4.3, Lemma~4.4 and Claim~4.5]{GLS}. Couple $R[U]$ with $k$ independent edge reservoirs of probability $p_R/k$ on $U$, one for each target color. Their union is stochastically dominated by $R[U]$ by independent per-edge coupling. Analyze only the smaller reservoirs. Process the colors in order and change only red. At the start of an iteration, reserve a red edge in $U$ disjoint from the used vertices $W$ of the current reservoir for each cycle of every unfinished color, where $W$ is closed under the current full red matching. Initially these edges exist by Section~2 and $W$ is empty. Reset $W$ at each new reservoir. There are at most $k\log^2 n$ reserved edges; different colors can share one.

If the current target has more than one cycle, choose its shortest cycle $C$ and remove its reserved red edge $uv$. The first move from $v$ must use a good pivot outside $C$ in the target, and outside the old cycle containing $uv$ in any other unfinished color if that cycle has order at most $n/2$. In each such color this means excluding the open path of order at most $n/2$, so the linear supply applies. Later moves only need to be good. Exclude all reservations except $uv$, all pairs touching $V(B)$ or $W$, and all pairs touching previously marked exploration vertices. At any state below these exclusions cost $o(n)$ and leave a fixed positive proportion of the good options. Also exclude all fixed-color neighbors of the vertex being moved.

For the two-ended search, a reservoir trial $yw$ at a node $y$ tests an untouched red pair $wb$ of the start-of-iteration matching and attaches $b$ as a child if successful. All successful pairs have both their vertices marked globally in the iteration. The roots $u,v$ are marked at the beginning but are allowed as centers; neither is a pivot. A node is queried only once as a center. Trials are fresh: every prior queried pair had a marked center, and no such center can appear as a new endpoint of a query. No final-layer node is queried as a center until the bridge search. All reservations other than $uv$ are protected from becoming either a center or a marked pair.

First construct a tree from $v$ of good rotations with $u$ held fixed, enforcing the outside restriction at the first level. At each node choose $\lfloor c_1n\rfloor$ eligible red pairs with one good endpoint each, for a sufficiently small constant $c_1>0$. The conditional offspring law is $\mathrm{Bin}(\lfloor c_1n\rfloor,p_R/k)$. Then construct a second tree from $u$ disjoint from all marked vertices of the first tree. For this universal tree do not require goodness: offer both orientations of all still eligible untouched red pairs, except forbidden fixed-color edges from the node. Test one pair at a time and stop with failure if both orientations succeed on any pair. As the pairs of the two trees are disjoint, the second tree's offered pivots remain present after every first-tree path, and along any second-tree path its later pivots are still untouched.

Grow both trees to depth $d_*=\lfloor0.64\log n/\log\log n\rfloor$, imposing a cap of $n^{3/4}$ nodes per tree. The cap failure probability is $o((\log n)^{-3})$: conditional offspring counts are bounded above by $\mathrm{Bin}(n,p_R/k)$ in stochastic order. The resulting dominating process has expected total size through depth $d_*$ at most $\sum_{j\leq d_*}(np_R/k)^j=n^{0.64+o(1)}$. The double-success failure costs at most $O(n^{3/4}n(p_R/k)^2)=o((\log n)^{-3})$. This can be bounded conditionally at each node by revealing the two statuses of a red pair together, before any marking they cause. Over all iterations in a round the used set has size $O(n^{3/4}\log^2 n)=o(n)$, since there are at most $\log^2 n$ merges, as verified below.

For a binomial offspring distribution with mean $\mu=\Theta_k(\log n)$, the chance of growing by less than $\mu/2$ in any generation before this depth, conditional until the first failure, is bounded in total by $\sum_{j\geq0}\exp(-c\mu(\mu/2)^j)=n^{-\Omega_k(1)}$. In particular the first tree provides at least $n^{0.60}$ leaves outside probability $o((\log n)^{-3})$. This is the growth argument of~\cite[Proposition~4.3]{GLS}.

Conditional on the first tree, fix one of its leaves $v^*$. Thin the universal tree conceptually to good rotations with $v^*$ fixed: at each reached node designate $\lfloor c_1n\rfloor$ offered good endpoints on distinct eligible pairs before the node's own trials. One can designate these from the state before the node begins its pair-by-pair queries; each pair at that node is queried once and successes on other pairs in that same node do not affect it. At any reached node goodness depends only on the first trajectory and the preceding universal path. The requisite linear supply applies to this near-matching. The designated trials have the conditional binomial offspring law in the exposure filtration; padding after a stop with fictitious binomial offspring proves the lower bound up to the already estimated cap and collision errors. Hence this fixed leaf has at least $n^{0.60}$ good partners outside probability $o((\log n)^{-3})$. Markov's inequality applied to the fraction of bad first-tree leaves shows that at least half the leaves have this many good partners, with the same order of failure probability. No independence of the thinnings is required.

The endpoint sets of the two trees are disjoint. Deleting the at most $k$ forbidden fixed edges per leaf leaves $\Omega(n^{1.20})$ compatible bridges, whose statuses have not been queried because neither end was a center. The chance none belongs to the current reservoir is $\exp(-\Omega_k(n^{0.20}\log n))$. Perform the two compatible rotation paths and add the bridge. In every color these steps do not split components; the bridge closes the open path. The first pivot merged the target's shortest cycle with another component, so the target cycle count drops and any Hamilton cycle already achieved stays Hamiltonian. A spanning alternating cycle when $n>2$ cannot contain a doubled edge.

To restore reservations, add both roots and all marked pairs to $W$. Every changed red pair is internal to this enlarged set and unchanged partners remain in it, so closure is preserved. The only lost reservation was $uv$. A merged cycle keeps a reservation from another constituent cycle, and an untouched cycle retains its old one. If a cycle lost the reservation and was transformed internally without merging, the outside requirement for the first move implies its original order was greater than $n/2$. There are at least $n/4$ red edges in this cycle, only $o(n)$ of which touch $V(B)\cup W$, and a fresh reservation is available. These checks are needed only for unfinished colors. This proves the invariants, including the at most $k\log^2 n$ total merges. Each uses $O(\log n/\log\log n)$ exchanges, so all accepted matchings and the exploratory paths remain within $\log^4 n$ of the original red matching.

The deterministic supply depends only on the initial matchings, and the per-iteration exploration estimates apply conditionally on the exposed history. They do not use the inclusion or the separation events as conditions. Specifically, when the initial near-factor counts and reservations hold we can run the protocol analyzing the independent reservoir with the given initial matchings; the initial cycle-count and reservation failures are bounded separately. Summing the $o((\log n)^{-3})$ errors over the merges gives $o(1)$. All final red edges lie in $G_0\cup B\cup R$, and hence in $G_{\tau_1}$ on the inclusion event. This proves Theorem~\ref{thm:main}. The result does not assert the bipartite version, simultaneous completion against an entire one-factorization, or bounds for growing $k$.

\noindent AI tools used: ChatGPT
\end{document}